\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathcal P}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Int}{int}
\newcommand{\shorttitle}{Deletion-robust quadrature}
\hypersetup{pdfauthor={Etsuo Kato},pdftitle={Optimal deletion-robust quadrature for arbitrary interior moment targets: Exact sample counts and stability of positive weights}}
\author{Etsuo Kato}
\date{28 December 2026}

\title{\color{navy}Optimal deletion-robust quadrature for arbitrary interior moment targets\\[5pt]\large Exact sample counts and stability of positive weights}
\begin{document}
\maketitle
\begin{abstract}
Fix an interior moment vector on an open real interval. To reproduce it after any loss of up to $r\ge1$ sites, with positive weights on every survivor and full affine span, the minimum count is $(k+1)(r+1)$ in degree $2k-1$ and one more in degree $2k$. Allowing zero weights saves exactly one site in either parity. In even degree every minimizing design for this relaxed problem splits into $r+1$ disjoint positive $(k+1)$-node rules. The even halfspace depth bound is attained precisely by mixtures of uniform laws on such node sets. In odd degree the analogous mixtures give depth $1/(k+1)$. For regular grids in half-angle coordinates we obtain matching bounds on the smallest reoptimized weight, uniform in the deletion budget and the number of extra sites. At the minimum even count, reoptimization improves exponential decay to polynomial decay without moving the sites.
\end{abstract}
\section{A design problem with prescribed moments}
Suppose measurements can fail after a sampling design has been installed. We wish to preserve the same polynomial averages after each failure pattern. The weights may depend on which measurements survive, and every surviving measurement must receive positive weight. There is no freedom to change the target after failures.

Let $I$ be a nonempty open interval, possibly unbounded. Write $\gamma_m(x)=(x,\ldots,x^m)$, and let $\mu\in\Int\conv\gamma_m(I)$, with interior in $\R^m$. On real polynomials $\PP_m$ of degree at most $m$, define $L(1)=1$ and $L(x^j)=\mu_j$ for $1\le j\le m$. Call distinct sites $x_1,\dots,x_n\in I$ robust if for every deletion set $S$ of size at most $r$, the target is interior to the convex hull of the surviving moment vectors. Equivalently, the survivors span affinely and there are weights
\begin{equation}\label{eq:weights}
 w_j>0\ (j\notin S),\qquad
 \sum_{j\notin S} w_j p(x_j)=L(p)\quad(p\in\PP_m).
\end{equation}
Indeed, from an interior point one can subtract a small positive fraction of the centroid and renormalize while remaining in the hull. Conversely a supporting hyperplane at a strictly positive average would contain every site. Vandermonde independence gives full dimension as soon as there are at least $m+1$ survivors.

\begin{theorem}\label{main}
For integers $k,r\ge1$, the minimum number $n_m(\mu,r;I)$ of robust sites is
\[
 \boxed{n_{2k-1}=(k+1)(r+1),\qquad n_{2k}=(k+1)(r+1)+1.}
\]
The number is independent of the interior target and of the open interval.
\end{theorem}

The target can be prescribed before choosing the sites. For example, for three deletions and moments through degree four, thirteen sites suffice for every interior vector, and twelve never suffice. The sites themselves depend on the vector. If the target need only belong to the surviving convex hull, twelve sites are necessary and sufficient in this example. Proposition~\ref{weak} proves this one-site difference in every degree.

The restriction $r\ge1$ matters. At $r=0$ the odd formula would give $k+1$ sites, fewer than the $2k$ needed for affine spanning when $k>1$.

\paragraph{Geometry of the deletion condition.}
By separation, robustness means that each open halfspace with boundary through $\mu$ contains at least $r+1$ sites on the curve. Indeed, a deficient side can be emptied, and every side meeting this threshold remains occupied. Points on the boundary do not count, a distinction from closed-halfspace Tukey depth. Equivalently, the vectors $\gamma_m(x_j)-\mu$ positively span $\R^m$ after up to $r$ removals. This is positive $(r+1)$-spanning \cite{mar81,mar84,hare,gale}, with the additional constraint that all vectors lie on a prescribed translate of the moment curve.

For unrestricted vector configurations in $\R^m$, the minimum size is $m-1+2(r+1)$ by Marcus \cite[Corollary~5]{mar84}, as recorded in \cite{hare}. The lower bound follows immediately by placing a hyperplane through $\mu$ and $m-1$ sites and counting the sites required on both open sides. In both parities Theorem~\ref{main} exceeds this bound by exactly $(k-1)(r-1)$. In the language of Gale duality \cite{gale}, rescale the translated vectors by positive weights representing $\mu$ so they sum to zero. They form a Gale diagram in which the complement of every set of at most $r$ indices positively spans. By the Gale face criterion these sets are faces of the dual configuration of dimension $n-m-1$, the condition of $r$-neighborliness. Tverberg theorems with tolerance \cite{tol} ask for intersecting hulls after deletions. Here one fixed target must remain interior to a single hull.

\paragraph{Quadrature.}
Positive quadrature with selected subsets of a given sample is studied in \cite{nested}. In our problem an adversary specifies which sites to remove. The lower bound uses Gaussian quadrature, whose node structure is studied in \cite{gauss}. The upper bound is related to rational quadrature with phase-dependent nodes \cite{CD} and to the orthogonality of Clark bases for finite Blaschke products \cite{Clark}. We give the finite matrix argument explicitly. The requirement that an arbitrary prescribed subset be annihilated motivates one additional column.

\paragraph{Results and scope.}
Sections~2 and~3 prove Theorem~\ref{main} and classify the even minimizers with zero weights allowed (Proposition~\ref{weak}). Corollary~\ref{mass} connects these counts to the depth problem in the companion paper \cite{A}. Proposition~\ref{mix} characterizes all measures attaining the even bound. Proposition~\ref{oddmix} gives a sufficient condition in odd degree. For the particular grids of Section~\ref{sec:grid}, Proposition~\ref{explicit} analyzes explicit product weights and Theorem~\ref{rates} gives the optimized rates. These estimates concern the specified targets only. Propositions~\ref{cubic} and~\ref{seven} show that a deletion pattern giving the sharp order need not minimize the weight exactly.

\section{A lower bound from sign intervals}
Put $q=k+1$ and $\ell=r+1$. For a robust design, every nonzero $p\in\PP_m$ with $L(p)=0$ is strictly positive at at least $\ell$ sites. Otherwise delete all its positive sites. The surviving hull could not have the target in its interior.

In odd degree take a positive representation before deletion and let $P$ be its monic orthogonal polynomial of degree $k$. Its $k$ roots $z_1<\cdots<z_k$ are simple and strictly between the extreme sites. Indeed, multiplying by the product over the interior sign changes would contradict orthogonality if there were fewer than $k$. There are more than $k$ support points, so this product times $P$ cannot vanish everywhere. The polynomials
\[
 -\frac{P^2}{x-z_1},\quad
 -\frac{P^2}{(x-z_i)(x-z_{i+1})}\ (1\le i<k),\quad
 \frac{P^2}{x-z_k}
\]
are multiples of $P$ by polynomials of degree at most $k-1$. They have zero expectation and are positive on the respective gaps only. These $q$ disjoint intervals each require $\ell$ sites. Roots themselves do not count.

For even degree remove the smallest site $a$ and set
\begin{equation}\label{drop}
 L_*(p)=\frac{L((x-a)p)}{L(x-a)}\quad(p\in\PP_{2k-1}).
\end{equation}
After up to $r\ge1$ deletions elsewhere, multiply the original weights by $x-a$ and normalize. Only the site $a$ acquires zero weight. At least $2k$ sites survive after removing it, so the resulting design is robust in odd degree. This proves the extra unit in the lower bound.

\section{An exact construction with prescribed nodes}
\begin{lemma}\label{even}
Let $a=a_0<a_1<\cdots<a_k<b$ be in $I$ and let $w_i>0$, $\sum_iw_i=1$. For the target $L(p)=\sum_iw_ip(a_i)$ on $\PP_{2k}$ there is a robust design of $N=q\ell+1$ sites in $[a,b)$, including $a$ as its smallest site.
\end{lemma}
\begin{proof}
We give the construction in three steps.

\paragraph{Phase and sites.}
Use a star to denote conjugation of polynomial coefficients. Define
\begin{align*}
 A(x)&=\prod_{i=0}^k(x-a_i),& A_i&=A/(x-a_i),& c_i&=1/(w_iA'(a_i)^2),\\
 f(x)&=C+\sum_i\frac{c_i}{x-a_i},& D&=A(f+\ii),& E&=x-a-\ii\epsilon,\\
 H&=E D^\ell,&g&=(H+H^*)/2,& Y&=D/D^* .
\end{align*}
Choose
\[
 \epsilon=b-a,\qquad C=-\sum_i\frac{c_i}{b-a_i}-\cot\frac{\pi}{8\ell}.
\]
The polynomial $D$ has no real roots since its imaginary part is $A$ and $D(a_i)=c_iA'(a_i)$. Let $\phi$ be the continuous argument of $D(x)/D(a)$ starting at zero. On each gap,
\[
 \phi'=-f'/(1+f^2)>0,\qquad \phi'(a_i)=1/c_i
\]
by continuity. The fall of $f$ from $+\infty$ to $-\infty$ gives an increase of $\pi$ per gap. Thus $\phi(a_i)=i\pi$ and $\phi(b)=q\pi-\pi/(8\ell)$.
Put
\[
 \theta(x)=\ell\phi(x)+\arctan((x-a)/\epsilon).
\]
Since $H(a)$ is nonzero and purely imaginary, $g(x)=0$ precisely at multiples of $\pi$ for $\theta$. The latter increases from zero to $(N-1)\pi+\pi/8$ on $[a,b]$. We have found $N$ distinct roots $x_j$ in $[a,b)$. Since $g(b)\ne0$ and $\deg g\le N$, we have $\deg g=N$ and all roots are simple. At each root
\begin{equation}\label{phase}
 Y_j^\ell=-E^*(x_j)/E(x_j),\qquad Y_j=Y(x_j).
\end{equation}
The right side is injective on the real axis, so the $Y_j$ are pairwise distinct on the unit circle.

\paragraph{A square matrix.}
Set $b_i=\sqrt{c_i}A_i$. These form a basis of $\PP_k$ with $L(b_i b_j)=\delta_{ij}$. At each site form the row of $N$ entries
\[
 U(x)=\left(\left(\frac{Y(x)^s b_i(x)}{D^*(x)}\right)_
 {0\le s<\ell,\ 0\le i\le k},\ \frac{\sqrt{\epsilon}}{E(x)}\right).
\]
For distinct real $x,t$ the identity
\[
 \frac{\sum_i b_i(x)b_i(t)}{D^*(x)D(t)}
 =\frac{1-Y(x)\overline{Y(t)}}{2\ii(t-x)}
\]
follows by expanding $f(x)-f(t)$, and extends over the $a_i$ by continuity. Summing the geometric progression in the inner product of two distinct rows gives, for the first $q\ell$ entries,
\[
 \frac{1-(Y(x)\overline{Y(t)})^\ell}{2\ii(t-x)}
 =-\frac{\epsilon}{E(x)E^*(t)}
\]
by \eqref{phase}. The final entry cancels this term. Also
\[
 \|U(x)\|^2=\ell\frac{\sum_i b_i(x)^2}{|D(x)|^2}
              +\frac{\epsilon}{|E(x)|^2}=\theta'(x).
\]
The normalized rows form a unitary matrix. Orthogonality of its columns gives, with $\beta_j=(\theta'(x_j)|D(x_j)|^2)^{-1}$,
\[
 \sum_j\beta_j b_i(x_j)b_{i'}(x_j)Y_j^{s-t}=\delta_{ii'}\delta_{st}.
\]
Products of elements of $\PP_k$ span $\PP_{2k}$. Taking all differences of the exponents therefore gives
\begin{equation}\label{modes}
 \sum_j\beta_j p(x_j)Y_j^d=\begin{cases}L(p)&d=0,\\0&1\le |d|\le r.\end{cases}
\end{equation}

\paragraph{Deleting the prescribed sites.}
The Laurent polynomial $W(y)=\prod_{s\in S}|y-Y_s|^2$ on the circle has frequencies between $-r$ and $r$. It is positive at every surviving $Y_j$ and zero at the rest. Only the constant term contributes to \eqref{modes} after multiplication by $W$. Taking $p=1$ shows that the normalized weights proportional to $\beta_jW(Y_j)$ give \eqref{eq:weights}. At least $N-r=kr+k+2\ge2k+1$ sites remain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
First prescribe $k$ distinct sites $a_1<\cdots<a_k$ with probability weights $v_i>0$ in odd degree. Choose $a<a_1$ and $b>a_k$ inside $I$. Give $a$ any positive mass and assign masses $v_i/(a_i-a)$ at the other nodes, then normalize. Lemma~\ref{even} followed by \eqref{drop} realizes the original odd target at $q\ell$ sites.

For a general interior target enclose it in a small simplex inside the moment hull. Write the vertices as finite convex combinations and take the union of the supports. This yields a full-dimensional finite positive representation. Use its $k$-node Gauss rule in odd degree. In even degree take the $(2k+1)$st moment of this particular representation as well, and use its $(k+1)$-node Gauss rule. In both cases the sign-change argument of Section 2 puts the nodes in $I$. Polynomial division by the orthogonal polynomial proves exactness, and testing squares of Lagrange basis polynomials proves positivity of the weights. Apply the odd construction or Lemma~\ref{even}, respectively. The lower bounds already proved are independent of the target.
\end{proof}

\subsection*{The exact cost of requiring positive weights}

\begin{prop}\label{weak}
Let $n_m^0$ denote the minimum number of distinct sites in $I$ such that $\mu$ belongs to the surviving convex hull after every deletion of at most $r$ sites. Under the hypotheses of Theorem~\ref{main},
\[
 \boxed{n^0_{2k-1}=q\ell-1,\qquad n^0_{2k}=q\ell.}
\]
In even degree a design is minimizing if and only if it is a disjoint union of $\ell$ supports of positive $q$-node quadrature rules for $L$ exact through degree $2k$. In odd degree every minimizing design contains all $k$ Gaussian nodes and exactly $r$ sites in each of the $q$ gaps of Section~2.
\end{prop}
\begin{proof}
By separation the condition is equivalent to requiring
\[
 \#\{j:p(x_j)\ge0\}\ge\ell
 \quad\text{whenever }p\in\PP_m,\quad L(p)=0.
\]
Indeed, removing all the nonnegative sites would leave no representation. Conversely, if the target lies outside a surviving hull, strict separation supplies such a polynomial negative on every survivor. For an empty hull the count already fails for $p=0$.

The count condition says exactly that the closed-halfspace Tukey depth of $\mu$ in the configuration of moment vectors is at least $\ell$, using counts rather than proportions (see \cite{depth} for related depth questions).

\paragraph{Disjoint rules.}
In either parity choose a finite positive representing probability measure $\nu$ with at least $k+2$ support points in $I$. To ensure this even when $k=1$, fix a probability measure on $k+2$ distinct points with moment vector $\eta$. For small $\omega>0$, $(\mu-\omega\eta)/(1-\omega)$ still belongs to the moment hull by interiority. Represent it by a finite convex combination and mix back the prescribed measure with mass $\omega$.

Use $\nu$ for all higher moments and let $P_j$ be its monic orthogonal polynomials through degree $k+1$. For background on canonical representations see \cite{ks,huy}. For related prescribed-node rules see \cite{bcb}. For all sufficiently small real $t$, the roots of $R_t=P_{k+1}+tP_k$ are simple and in $I$, by continuity. Division gives exactness through degree $2k$ since the divisor is orthogonal to $\PP_{k-1}$. The interpolatory weights are positive by testing squared cardinal polynomials. Different $t$ give disjoint supports since consecutive orthogonal polynomials have no common root. Indeed, expanding $xP_j$ in the monic orthogonal basis leaves only $P_{j+1},P_j,P_{j-1}$ by orthogonality, with coefficient $\|P_j\|^2/\|P_{j-1}\|^2>0$ on $P_{j-1}$. A common root would propagate to $P_0=1$.

In even degree take $\ell$ such rules at distinct parameters. In odd degree combine $r$ of them with the $k$-node Gauss rule supported on the roots of $P_k$, disjoint from every other rule by the same recurrence. In each case some rule survives intact. Assigning zero to the other survivors gives the two upper bounds.

\paragraph{Even lower bound.}
For a proposed design choose a small $t$ such that none of its sites is a root of $R_t$. Each site excludes at most one parameter since $P_k,P_{k+1}$ have no common root. Write $y_0<\cdots<y_k$ for the roots. Consider
\[
 -\frac{R_t^2}{(x-y_i)(x-y_{i+1})}\quad(0\le i<k),
 \qquad \frac{R_t^2}{(x-y_0)(x-y_k)}.
\]
Each is $R_t$ times a polynomial of degree $k-1$, hence has zero mean. None vanishes at a site. Their positive sets on the design partition it into $k$ bounded gaps and the union of the two exterior intervals. Each part requires $\ell$ sites, giving $n\ge q\ell$.

\paragraph{Classification in even degree.}
Suppose $n=q\ell$. We vary $t$ over the whole real line. With norms taken in $L^2(\nu)$, the diagonal Christoffel--Darboux identity gives
\[
 P_{k+1}'P_k-P_{k+1}P_k'
   =\|P_k\|^2\sum_{j=0}^k P_j^2/\|P_j\|^2>0.
\]
Indeed, differentiating the monic recurrence above and subtracting the cross terms gives the identity by telescoping. Thus $\Phi=-P_{k+1}/P_k$ has negative derivative wherever finite. Its poles are simple and $\Phi(x)=-x+O(1)$ at infinity. On each of the $q$ components of $\R$ minus the roots of $P_k$, it decreases from $+\infty$ to $-\infty$. Consequently the roots $y_i(t)$ of $R_t$ are simple and move strictly to the left as $t$ increases.

The even lower bound used only orthogonality and real simple roots, so it applies even when some roots lie outside $I$. Except at finitely many parameters where a root meets a site, each of the $q$ regions contains exactly $\ell$ sites. At any exceptional parameter $t_0$, put $\chi_i=1$ if $y_i(t_0)$ is a site and $0$ otherwise. As $t$ crosses $t_0$ from below, the count in each bounded interval $(y_i(t),y_{i+1}(t))$, $0\le i<k$, changes by $\chi_i-\chi_{i+1}$. The exterior count changes by $\chi_k-\chi_0$. All counts equal $\ell$ on both sides, so all $\chi_i$ coincide. At least one equals one, hence all $q$ roots are sites.

Every site off the zeros of $P_k$ belongs to exactly one such block, at $t=\Phi(x)$. The number of sites left over is divisible by $q$ and at most $k=q-1$, hence zero. Each block gives a positive rule by the division and square tests above. Conversely, among any $\ell$ disjoint such rules at least one survives intact. The family of monic polynomials $R_t$ is intrinsic to $L$: any two choices of $P_{k+1}$ differ by a polynomial of degree at most $k$ orthogonal to $\PP_{k-1}$, hence by a multiple of $P_k$.

\paragraph{Odd lower bound.}
The roots $z_1,\ldots,z_k$ of $P_k$ depend only on the prescribed moments through degree $2k-1$, by the orthogonality equations and positive definiteness on $\PP_{k-1}$. Write $c$ for the number of roots that are sites. Choose one root $z_*$, taking a nonsite if $c<k$. Let $v_*$ be its Gauss weight and interpolate $h\in\PP_{k-1}$ with
\[
 h(z_*)=(1-v_*)/v_*,\qquad h(z_i)=-1\quad(z_i\ne z_*).
\]
Then $L(h)=0$ by Gaussian exactness, including $h=0$ when $k=1$.

For each of the $q$ test polynomials $p$ of Section~2, replace $p$ by $p+\xi h$. At all sites off the roots its sign is unchanged for sufficiently small $\xi>0$ by finiteness. At the roots only $z_*$ can contribute to the nonnegative count. If $c<k$, each open gap therefore contains at least $\ell$ sites, giving $n\ge q\ell$. If $c=k$, each contains at least $\ell-1$ sites, giving
\[
 n\ge k+q(\ell-1)=q\ell-1.
\]
Equality forces the stated counts.
\end{proof}

At these minima at least $kr+k$ sites survive in odd degree and $kr+k+1$ in even degree. Since $r\ge1$, Vandermonde independence already guarantees full affine span. Thus requiring strictly positive weights on every survivor costs exactly one site even if affine spanning is imposed in both problems.

\subsection*{Halfspace depth and atoms}
Let $\pi$ be a Borel probability measure on $I$. For the prescribed interior target $\mu$, write $D_m(\mu;\pi)$ for the infimum of $\pi\{x:p(x)\ge0\}$ over nonzero $p\in\PP_m$ with $L(p)=0$. This is the closed-halfspace depth of $\mu$ under the image of $\pi$ by $\gamma_m$. The measure $\pi$ need not represent the target or even have finite moments. For background on halfspace depth for general measures see \cite{ray}.

\begin{cor}\label{mass}
In degree $2k$ one has $qD_{2k}(\mu;\pi)\le1$. In degree $2k-1$, let $z_i$ be the Gaussian nodes of the target and put $a_i=\pi(\{z_i\})$. Then
\[
 qD_{2k-1}(\mu;\pi)\le 1-\sum_{i=1}^k a_i+q\min_i a_i.
\]
In particular, the depth is at most $1/q$ in either parity for every atomless $\pi$.
\end{cor}
\begin{proof}
In even degree choose a small $t$ for which no root of $R_t$ is an atom of $\pi$. There are at most countably many excluded parameters because different rules have disjoint supports. The $q$ tests in the even lower bound of Proposition~\ref{weak} partition $I$ up to a null set, so their nonnegative masses sum to one.

In odd degree take $z_*$ of least mass in the interpolation argument of Proposition~\ref{weak}. For each gap $G$ and its test $p$, the indicator of $p+\xi h\ge0$ converges pointwise as $\xi\downarrow0$ to the indicator of $G\cup\{z_*\}$. This includes $k=1$, when $h=0$. Bounded convergence gives $D_{2k-1}(\mu;\pi)\le\pi(G)+\pi(\{z_*\})$. Sum over the $q$ gaps.
\end{proof}

For the uniform law on $n$ distinct sites this yields $nD_{2k}\le n/q$ and $nD_{2k-1}\le(n+1)/q$. The extra unit in the odd numerator is possible only if all Gaussian nodes are sites. For example, when they are all present the numerator is $n-k+q=n+1$.

\begin{prop}[Equality in even degree]\label{mix}
Fix $m=2k$ and use $\Phi$ and the ordered roots $y_i(t)$ of $R_t$ from the proof of Proposition~\ref{weak}. Set
\[
 \mathcal T_I=\{t\in\R:y_i(t)\in I\quad\forall 0\le i\le k\}.
\]
Then $D_{2k}(\mu;\pi)=1/q$ if and only if there is a Borel probability measure $\kappa$ on $\mathcal T_I$ satisfying
\begin{equation}\label{mixture}
 \pi=\int_{\mathcal T_I}\left(\frac1q\sum_{i=0}^k\delta_{y_i(t)}\right)\dd\kappa(t).
\end{equation}
For the chosen parametrization this mixing law is unique. If $I$ is bounded and at least one zero of $P_k$ belongs to the support of $\pi$, then $D_{2k}(\mu;\pi)<1/q$.
\end{prop}
\begin{proof}
For each $t\in\mathcal T_I$ the $q$ nodes support a positive quadrature rule exact through degree $2k$. When $L(p)=0$, some node must have $p\ge0$. The uniform law on those nodes therefore gives mass at least $1/q$ to $\{p\ge0\}$, even when the quadrature weights differ. Integration and Corollary~\ref{mass} give equality.

Conversely, assume equality and extend $\pi$ by zero outside $I$. Let $B_0,\ldots,B_k$ be the components of $\R\setminus\{z_1,\ldots,z_k\}$ in increasing order, where the $z_i$ are the roots of $P_k$. Each restriction $\Phi|_{B_i}$ is a decreasing homeomorphism onto $\R$ with inverse $y_i$. Thus $\mathcal T_I$ is open. Define finite measures
\[
 \nu_i(E)=\pi\{x\in B_i:\Phi(x)\in E\}
 \qquad(E\subset\R\text{ Borel}).
\]
Call $t$ regular if none of the $y_i(t)$ is an atom of $\pi$. Only countably many parameters are excluded. For every regular $t$, the $k$ bounded gaps between successive roots and the exterior region each have mass exactly $1/q$. Indeed the even tests of Proposition~\ref{weak} work for all real $t$, their boundaries are null, and the masses sum to one.

For regular $s<t$, the mass of $(y_i(t),y_{i+1}(t))$ minus that of $(y_i(s),y_{i+1}(s))$ equals
\[
 \nu_i((s,t))-\nu_{i+1}((s,t))=0,\qquad 0\le i<k.
\]
The left endpoint moves left and adds mass, while the right endpoint moves left and removes mass. Continuity from below extends the equality to arbitrary open intervals by taking increasing intervals with regular endpoints. These intervals determine finite Borel measures by the $\pi$--$\lambda$ theorem, so $\nu_0=\cdots=\nu_k=:\nu$. At a regular $t$ we have $\nu(\{t\})=\pi(\{y_0(t)\})=0$. Thus the exterior mass is
\[
 \pi((-\infty,y_0(t)))+\pi((y_k(t),\infty))
 =\nu((t,\infty))+\nu((-\infty,t))=\nu(\R).
\]
Hence $\nu(\R)=1/q$. The branches exhaust the mass, leaving no atoms at the $z_i$. Since each $y_i$ sends $\nu$ back to the restriction of $\pi$ to $B_i$, we have $y_i(t)\in I$ for $\nu$-almost every $t$ simultaneously for all $i$. This proves \eqref{mixture} with $\kappa=q\nu$. As the poles are $\pi$-null, $\Phi$ is defined $\pi$-almost everywhere. Pushing \eqref{mixture} forward by $\Phi$ recovers $\kappa$ uniquely since $\Phi(y_i(t))=t$.

Finally, if $I$ is bounded, $\mathcal T_I$ is bounded because $y_0(t)\to-\infty$ as $t\to+\infty$ and $y_k(t)\to+\infty$ as $t\to-\infty$. The continuous images of $\overline{\mathcal T_I}$ under the $y_i$ are compact subsets of their respective branches. The mixture thus gives zero mass to some neighborhood of each $z_i$.
\end{proof}

For example, in degree two with $L(x)=0$, $L(x^2)=1$ and $I=\R$, each pair of nodes has product $-1$: its monic quadratic has zero mean. Equality therefore amounts to choosing $u>0$ at random and then choosing between $u$ and $-1/u$ with equal probabilities. The quadrature weights on this pair are $1/(1+u^2)$ and $u^2/(1+u^2)$, respectively.

\begin{prop}[A sufficient condition in odd degree]\label{oddmix}
Let $m=2k-1$ and let $(X_0,\ldots,X_k)$ be a random ordered tuple of $q=k+1$ distinct sites in $I$. Suppose almost every tuple supports a positive quadrature rule exact for $L$ on $\PP_{2k-1}$. Define
\[
 \pi(E)=\frac1q\sum_{i=0}^k\Pr(X_i\in E)
 \qquad E\in\mathcal B(I).
\]
Then $\pi$ assigns zero mass to every Gaussian node and $D_{2k-1}(\mu;\pi)=1/q$.
\end{prop}
\begin{proof}
Write $P_k$ for the monic Gaussian polynomial. Suppose a tuple supporting such a rule contains $j\ge1$ of its roots. At least one site $x_*$ is not a root because the tuple contains $k+1$ distinct sites. Form $g$ as the product of $x-x_i$ over all nonroot sites other than $x_*$, with empty product one. Then $\deg g=k-j\le k-1$, so $L(P_kg)=0$. Yet in the quadrature sum the term at $x_*$ alone is nonzero, a contradiction. Each gap test in Section~2 is now nonzero at every site and has zero quadrature average, so it is positive at some site. The $q$ disjoint gaps therefore contain exactly one site each. Thus every Gaussian node is avoided almost surely, and Corollary~\ref{mass} gives the upper bound $1/q$.

For any $p$ with $L(p)=0$, positivity and exactness force $p$ to be nonnegative on at least one site of almost every tuple. Taking the expectation of this count and dividing by $q$ gives the reverse inequality.
\end{proof}

In odd degree $1/q$ is the upper bound under the condition of zero mass at the Gaussian nodes. Without this condition, even a law with depth exactly $1/q$ need not admit the mixture representation. In degree one place masses $1/2,1/10,2/5$ at three sites respectively below, at and above the target. The smaller closed halfline mass is $1/2$, yet the target is an atom. Conversely, if the target has zero mass and the depth is $1/2$, each side has mass $1/2$. Drawing a point independently from each conditional law yields the required two-node mixture, since each pair strictly brackets the target.

\paragraph{Relation to the companion paper.}
For the uniform law on $[-1,1]$ the atomless bound recovers the upper estimate in \cite[Corollary~6.2]{A}. Endpoints have zero mass. Both papers use the same Gaussian gap polynomials of Section~2. The companion paper fixes the distribution and maximizes depth over targets, proving uniqueness and a stronger odd-dimensional bound $1/d_{2k-1}\ge k+1+10^{-2}$ for $k\ge2$, where $d_m$ is the maximum depth. Here we fix the target and choose finitely many sites, then study surviving weights. For the related zero-mean extremal problem on an interval see \cite{ar}.

\paragraph{Sampling interpretation.}
With the convention that a Hermite--Biehler polynomial has its zeros below the real axis, use $H^*$: $f$ has positive imaginary part below the axis, so $D$ has all its zeros above it, as does $E$. In polynomial de Branges sampling \cite{db}, the normalized evaluations on the zeros of $\Re H$ have the form $F(x_j)/(|H(x_j)|\sqrt{\theta'(x_j)})$ up to phases, for norm squared $\pi^{-1}\int_\R |F/H|^2\dd x$. Taking $F=E b_i D^s(D^*)^{\ell-1-s}$ recovers the first columns above up to a common phase in each row. The factor $E$ raises the dimension from $q\ell$ to $q\ell+1$. The matrix proof establishes the identities directly.

\section{A regular design and its explicit weights}\label{sec:grid}
Write $\T=\R/\mathbb Z$ with normalized Lebesgue measure. Here we take $s=0$ and $N=q\ell+1$. Set
\[
 u_j=-\tfrac12+(j+\tfrac12)/N,\quad x_j=\tan(\pi u_j),\quad
 y_j=e^{2\pi\ii q u_j},\qquad 0\le j<N.
\]
The map $p\mapsto T_p(u)=\cos^{2k}(\pi u)p(\tan(\pi u))$ extends to a linear bijection from $\PP_{2k}$ to the real trigonometric polynomials of degree at most $k$. Indeed expanding the sine and cosine powers gives the asserted bandwidth, and the map is injective between spaces of the same dimension. Define the even target
\[
 L(p)=C_k^{-1}\int_{\T}T_p,\qquad C_k=4^{-k}\binom{2k}k.
\]
Because $\gcd(q,N)=1$, the $y_j$ form a rotated regular polygon. For $|S|\le r$ put
\[
 W_j=\prod_{a\in S}|y_j-y_a|^2,\qquad
 \pi_j=\frac{\cos^{2k}(\pi u_j)W_j}{C_k\sum_i W_i}.
\]
These weights reproduce $L$. Indeed $W$ has frequencies $qh$ with $|h|\le r$, and $0<|\nu+qh|\le N-2$ whenever $0<|\nu|\le k$. The grid average of $WT_p$ is therefore the product of the grid average of $W$ and the integral of $T_p$.

\begin{prop}\label{explicit}
Let $\rho_{\rm prod}=\min_{|S|\le r}\min_{j\notin S}\pi_j$. For fixed $k$,
\[
 \lim_{r\to\infty}\frac{-\log\rho_{\rm prod}}{N}
 =4\int_0^{1/(2q)}\log\cot(\pi t)\dd t>0 .
\]
For each fixed survivor, relabel the $y$-polygon in circular order starting at that point. For exactly $d$ deletions the worst case is attained among the $d+1$ sets $\{-a,\ldots,-1\}\cup\{1,\ldots,d-a\}$, $0\le a\le d$, with empty ranges omitted.
\end{prop}
\begin{proof}
In $\sum_i W_i/W_0$ the factor depending on a single deleted position $b$ is
\[
 (\cos(\pi i/N)-\cot(\pi b/N)\sin(\pi i/N))^2 .
\]
With the other positions fixed the sum is strictly convex in $\cot(\pi b/N)$, since a nonzero index outside the other deletions remains. Each maximizing position must be an endpoint of the available ordered list. Thus no deleted position can have undeleted positions on both sides within $1,\ldots,N-1$. This proves the finite reduction.

Let $A_r,B_r$ be the products of the smallest and largest $r$ squared chord distances from one vertex to the other vertices. For all $d\le r$, $W_i/\sum_jW_j\ge A_r/(NB_r)$ at a survivor because $A_d/B_d$ is nonincreasing. Delete the $r$ nearest neighbors of a vertex minimizing the cosine factor. A vertex closest to its antipode survives and has product $B'_r$, giving the upper bound $A_r/B'_r$ for the ratio there at the chosen vertex. The smallest cosine power is $\sin^{2k}(\pi/(2N))$ and contributes $o(N)$ to the logarithm.
With $\lambda=1/(2q)$, pairing the distances on the two sides gives
\[
 \frac{\log A_r}N\to2\int_0^\lambda\log(4\sin^2\pi t)\dd t,\qquad
 \frac{\log B_r}N,\frac{\log B'_r}N\to2\int_0^\lambda\log(4\cos^2\pi t)\dd t .
\]
For the first sum subtract $2\log t$ and use Stirling's formula on the singular part. In the other sums paired distances from the antipode differ by at most a constant number of grid steps and stay away from the singularity. Subtracting the limits proves the claim.
\end{proof}

\section{Choosing the weights after deletion}
For surviving indices $J$ let $\tau(J)$ be the maximum, over nonnegative representations of $L$ on $J$, of their smallest weight. Put $\rho^*=\min_{|S|\le r}\tau(S^c)$, with value zero if a required representation fails to exist.

\begin{lemma}\label{dual}
For a full-dimensional surviving configuration admitting a nonnegative representation,
\[
 \tau(J)=\min_{\substack{0\ne p\in\PP_m\\p(x_j)\ge0,\ j\in J}}
 \frac{L(p)}{\sum_{j\in J}p(x_j)} .
\]
A positive lower bound for the quotient also implies existence.
\end{lemma}
\begin{proof}
All weights can be at least $t\ge0$ precisely when $L-t\sum_{j\in J}\mathrm{ev}_{x_j}$ is in the closed cone generated by the evaluations. Separation gives the formula. The denominator is positive by injectivity, and its unit slice in the indicated cone of polynomials is compact.
\end{proof}

The continuous sign-measure problem for trigonometric polynomials is classical. In particular, the sharp fraction $1/(k+1)$ for zero mean is due to Babenko \cite{bab} in the setting of Taikov's problem, as reviewed by Ismailov \cite{sign}. For trigonometric polynomials with nonpositive integral, Ismoilov \cite{ism} minimizes the radius outside which the polynomial is nonnegative. See also \cite{cir} for bandlimited functions. Our hypothesis counts negative samples on a single grid, without requiring them to lie in one arc. We bound the mean from below in terms of the deficit in this count.

\begin{lemma}[Grid estimate]\label{margin}
Let $N=q(r+1)+1+s$ with integer $s\ge0$ and put
\[
 \delta=\frac1q-\frac{r+1}{N}=\frac{1+s}{qN}.
\]
Let $k,r\ge1$. Suppose that for some $\sigma\in\T$ a real trigonometric polynomial $T$ of degree at most $k$ satisfies
\[
 \#\{0\le j<N:T(\sigma+j/N)<0\}\le r.
\]
Then for every such $N$,
\[
 \int_\T T\ge c_k\delta\|T\|_\infty
\]
for some $c_k>0$ independent of $r,s$ and of the rotation.
\end{lemma}
\begin{proof}
We first prove strict positivity for each grid size.
Write $u_j=\sigma+j/N$, let $S$ index the negative samples and set
\[
 W(u)=\prod_{a\in S}|e^{2\pi\ii qu}-e^{2\pi\ii qu_a}|^2,\qquad
 A_N(F)=N^{-1}\sum_{j=0}^{N-1} F(u_j).
\]
The frequencies of $W$ are multiples of $q>k$ and the degree of $WT$ is at most $qr+k<N$. Thus $A_N(WT)=A_N(W)\int_\T T$. Repeated phases can make $W$ vanish at additional sites. Each phase occurs $g=\gcd(q,N)$ times, so at least $N-gr$ samples have $W>0$. Since $g$ divides $N-q(r+1)=1+s>0$,
\[
 N-gr\ge q+g+r(q-g)\ge2q>2k.
\]
At these samples $T\ge0$, and a nonzero $T$ cannot vanish at all of them. Hence $A_N(WT)>0$ and $\int T>0$ for every nonzero admissible $T$.

\paragraph{Uniform estimate.}
For fixed $N,r$ the pairs $(\sigma,T)$ satisfying the count and $\|T\|_\infty=1$ form a compact set. Indeed, having at least $r+1$ strictly negative samples is open. The mean therefore has a positive minimum. Since bounded $N$ allows only finitely many $(r,s)$, failure of the uniform bound would give a sequence $N\to\infty$ with $\|T\|_\infty=1$ and $\int T\le o(1)\delta$. Pass to a subsequence converging in $C^2$ to $T_0$ by finite dimensionality. Its mean is nonpositive and its negative set has length at most $1/q$, by counting grid points in compact subintervals of that set.

Every orbit $u+j/q$, $0\le j<q$, has sum $q\int T_0$. Almost every orbit avoids zeros and must contain a negative point. Integration of the count shows that the negative length is $1/q$ and almost every orbit contains exactly one negative point. Since $0<1/q<1$ and the nonzero polynomial $T_0$ has finitely many zeros, it takes both signs. Hence a sign change exists. At a sign change all other orbit values must be nonnegative, since a strictly negative one would give two negative values on a set of positive length. Thus the entire orbit is zero and the mean is zero.

Two distinct sign-change orbits would give $2q>2k$ zeros. Thus sign changes occur on one orbit. The negative length forces exactly one negative arc between consecutive orbit points, up to isolated zeros. Its endpoints contribute at least two zeros counted with multiplicity, and the other $q-2$ orbit points contribute at least $2(q-2)$. This exhausts $2k$. The endpoints are simple, all other orbit points are double, and there are no further zeros.

For sufficiently late terms the main negative interval has left endpoint $u$ and length $\lambda\to1/q$. Other negative intervals occur only near the double zeros, at most one per neighborhood by strict convexity there. Write $\zeta$ for their total length and $\Delta=1/q-\lambda$. An open interval of length $l$ contains at least $Nl-1$ grid points. Applying this first to the main interval and then to all intervals gives
\[
 \Delta\ge\delta,\qquad \zeta\le \Delta+(k-1)/N\le(1+q(k-1))\Delta.
\]
The slope at the right endpoint stays bounded below on a fixed neighborhood, so $T(u+1/q)\ge c\Delta$. All remaining orbit points are outside the main interval. On any secondary negative interval the depth of the dip is at most a constant times its squared length by the uniform second derivative bound and the two endpoint zeros. Writing $v=u+\lambda$ for the right endpoint, we have $T(u)=0$ and $u+1/q=v+\Delta$. Since the orbit average integrates every frequency of degree at most $k=q-1$ exactly,
\[
 q\int_{\T} T=\sum_{j=0}^{q-1}T(u+j/q)\ge c\Delta-C\zeta^2 .
\]
Since $\Delta\to0$, this contradicts the assumed upper estimate.
\end{proof}

\section{Matching rates for a family of grids}\label{sec:rates}
Use the grid and target of Section~\ref{sec:grid} for each $N=q(r+1)+1+s$, allowing $s\ge0$. We no longer require $\gcd(q,N)=1$. In odd degree remove the smallest site $a=x_0$ and use \eqref{drop}. There are $N-1$ sites in this case and the target depends on $N$.

\begin{theorem}\label{rates}
For fixed $k\ge1$ and every admissible $N$, the designs with $N$ even-degree sites and $N-1$ odd-degree sites are robust and
\[
 \boxed{\begin{aligned}
 \rho^*_{2k}&\asymp_k\frac{1+s}{N^{2k+1}} &&(k\ge1),\\
 \rho^*_{2k-1}&\asymp_k\frac{1+s}{\ell N^{2k-1}} &&(k\ge2),\\
 \rho^*_1&\asymp\frac{1+s}{N(N+\ell\log N)}.&
 \end{aligned}}
\]
The constants are uniform in $r\ge1,s\ge0$ with $\ell=r+1$ and $N=q\ell+1+s$.
\end{theorem}
\begin{proof}
Lemmas~\ref{dual} and~\ref{margin} give robustness in even degree for every admissible $N$. Indeed every nonzero dual test has strictly positive mean after the trigonometric transformation, and the normalized dual slice is compact. There are at least $2k+1$ survivors. Equation~\eqref{drop} then gives odd robustness. Thus for fixed $k$ it suffices to prove the comparisons for sufficiently large $N$, since finitely many positive ratios can be absorbed into the constants.

In even degree, a dual test polynomial gives $T=T_p$ with at most $r$ negative grid values. The denominator in Lemma~\ref{dual} satisfies
\[
 \sum_{j\in J}p(x_j)\le\|T\|_\infty\sum_j\cos^{-2k}(\pi u_j)
 \le C N^{2k}\|T\|_\infty ,
\]
by comparison with the sum of inverse $2k$th powers of the distances, in grid units, from the pole. Lemma~\ref{margin} proves the lower bound.

For an upper bound start at a grid point $u_*$ and use $v=u-u_*$ modulo one. Put $b=(r+1)/N=1/q-\delta$ and
\[
 T_b(v)=\sin(\pi v)\sin(\pi(v-b))
         \prod_{j=2}^{q-1}\sin^2(\pi(v-j/q)).
\]
The empty product is one. This is a periodic polynomial of trigonometric degree at most $k$. Delete the $r$ grid points strictly between $0$ and $b$. The remaining values are nonnegative. At $b=1/q$ the mean vanishes by sampling on the $q$-orbit of zero. A uniform derivative bound in $b$ gives $\int T_b=O_k(\delta)$. Choose $u_*$ so that the relative coordinate of the pole is within $1/(2N)$ of $1-1/(2q)$. At a nearest vertex to the pole the value is bounded below independently of $b\in[0,1/q]$ for large $N$. This vertex survives and contributes at least $cN^{2k}$ to the denominator.

For odd degree set $T=T_{(x-a)p}$. These are exactly the trigonometric polynomials of degree at most $k$ vanishing at $u_0$. Since $L(x)=0$, the dual quotient becomes
\[
 \frac{\int T}{C_k\sum_{j\in J}
  \dfrac{-a}{x_j-a}\dfrac{T(u_j)}{\cos^{2k}(\pi u_j)}} .
\]
For $j>0$ the factor $(-a)/(x_j-a)$ is bounded above and below by positive constants for large $N$, as $x_1/a\to1/3$ and $x_{N-1}=-a$. Write $B_J(T)$ for the entire denominator. Normalize $\|T\|_\infty=1$. Since $T(u_0)=0$, at most $r$ points on the full grid have negative values.

\paragraph{Controlling the slope at the removed point.}
Let $\alpha=T'(u_0)$ and $\|T''\|_\infty\le M_k$ by finite dimensionality. If $\alpha\ne0$, move in the direction of decreasing $T$ at $u_0$. Among the first $\ell$ grid points in this direction, at least one has nonnegative value. At its distance $h\le\ell/N$, Taylor's formula gives
\[
 0\le-|\alpha|h+M_k h^2/2,\qquad |\alpha|\le M_k\ell/(2N).
\]
The last bound also holds for $\alpha=0$. For $d=\min(j,N-j)$, $1\le j<N$, we have $\cos(\pi u_j)\asymp d/N$ and hence
\[
 |T(u_j)|\le C_k'(\ell d+d^2)/N^2,\qquad
 B_J(T)\lesssim_k N^{2k-2}\sum_{d=1}^N
       (\ell d^{1-2k}+d^{2-2k}).
\]
Here and below $\lesssim_k$ allows a constant depending only on $k$. The sum is of order $\ell$ for $k\ge2$ since both series converge. For $k=1$ it is of order $N+\ell\log N$. Lemma~\ref{margin} supplies the numerator bound $c_k\delta$. Since all survivor counts exceed the degree, Lemma~\ref{dual} gives existence and the asserted lower estimates.

\paragraph{Matching test.}
Take $u_*=u_0$ in $T_b$ and delete indices $1,\ldots,r$. At $v=1-d/N$ for $1\le d\le N/(3q)$ the two unsquared factors satisfy
\[
 \sin(\pi v)\asymp d/N,\qquad
 \sin(\pi(v-b))=\sin\!\left(\pi(d+\ell)/N\right)
 \asymp_k (d+\ell)/N .
\]
Indeed $(d+\ell)/N\le4/(3q)\le2/3$. The squared factors stay uniformly positive since $v$ stays separated modulo one from $j/q$ for $2\le j<q$. Thus
\[
 B_J(T_b)\gtrsim_k N^{2k-2}
 \sum_{1\le d\le N/(3q)}(\ell d^{1-2k}+d^{2-2k}).
\]
Truncation preserves both orders. Using $\int T_b\lesssim_k\delta=(1+s)/(qN)$ gives the matching upper bounds.
\end{proof}

When $\ell\ge cN$ for fixed $c>0$, the odd rates simplify to $(1+s)/N^{2k}$ for $k\ge2$ and $(1+s)/(N^2\log N)$ for $k=1$, up to constants depending on $k,c$. The second sine above can be small when $\ell=o(N)$. In degree one the two denominator terms balance at $\ell\asymp N/\log N$.

\begin{cor}
For fixed $r$ in degree one, $N\rho^*_1\to1$ as $N\to\infty$.
\end{cor}
\begin{proof}
Here $L(x^2)=1$ and $\mu=L_*(x)=1/|a|=O(N^{-1})$. Write $m_-,m_+$ for the smallest and largest surviving sites, $M=|J|$ and $Z=\sum_{j\in J}x_j$. Every affine polynomial nonnegative on $J$ is a nonnegative combination of $x-m_-$ and $m_+-x$. Lemma~\ref{dual} gives
\[
 \tau(J)=\min\left\{\frac{\mu-m_-}{Z-Mm_-},
                    \frac{m_+-\mu}{Mm_+-Z}\right\}.
\]
The first and last $r+1$ available sites each retain at least one member, so $-m_-,m_+\gtrsim_r N$ by the tangent formula. The full grid sums to zero by symmetry and each removed term is $O(N)$, so $Z=O_r(N)$. Both ratios are $N^{-1}(1+O_r(N^{-1}))$ uniformly since $M=N+O_r(1)$. Taking the minimum proves the claim.
\end{proof}

For $s=0$, Proposition~\ref{explicit} and Theorem~\ref{rates} concern exactly the same even sites and target. Thus exponential decay of the smallest product weight is avoidable without moving any site. For $s>0$ we rebuild the polygon. The theorem does not describe nested augmentation of a fixed design.

\section{Exact deletion patterns and open problems}
The deletion block used in Theorem~\ref{rates} attains the correct order. Exact minimization selects a different site both at the minimum grid size in degree three ($s=0$) and with one extra site in degree seven ($s=1$).

\begin{prop}\label{cubic}
For degree three, $r=1$ and $N=7$, the unique deletion pattern attaining $\rho_3^*$ is $S=\{4\}$. In particular, deleting index $1$ gives a strictly larger optimized minimum weight.
\end{prop}
\begin{proof}
Put $u=\tan(\pi/7)$, $v=\tan(2\pi/7)$ and $A=\tan(3\pi/7)$. After dropping $x_0=-A$ the sites in order are $-v,-u,0,u,v,A$. The even target has second and fourth moments $1/3$ and $1$ by integration of the sine and cosine powers. Thus \eqref{drop} gives
\[
 (L_*(1),L_*(x),L_*(x^2),L_*(x^3))=(1,1/(3A),1/3,1/A).
\]
For each survivor set $J$ minimize the quotient in Lemma~\ref{dual} on the slice $\sum_{j\in J}p(x_j)=1$. This compact polytope has a minimizing vertex. At a vertex at least three distinct evaluations must vanish, since fewer active constraints together with the normalization leave a nonzero feasible perturbation in both directions. Hence it suffices to consider triples of surviving roots $a,b,c$ for which $p=(x-a)(x-b)(x-c)$ has the same sign at all remaining survivors. Changing the overall sign leaves the quotient unchanged. Its numerator for the monic choice is
\[
 L_*(p)=1/A-(a+b+c)/3+(ab+bc+ca)/(3A)-abc.
\]
The table gives strict integer bounds for the scaled minima. Root indices refer to the original grid.
\begin{center}
\begin{tabular}{crrr}
\toprule
Deleted index & Minimizing roots & Lower bound for $10^9\tau(J)$ & Upper bound\\
\midrule
None & $1,3,4$ & 4438913 & 4438914\\
1 & $2,4,5$ & 1399801 & 1399802\\
2 & $1,3,4$ & 4455023 & 4455024\\
3 & $1,2,4$ & 3064348 & 3064349\\
4 & $1,3,5$ & 1395002 & 1395003\\
5 & $1,3,4$ & 4550483 & 4550484\\
6 & $2,3,5$ & 26966081 & 26966082\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, the following rational interval calculation certifies the bounds. The identity for $\Im(1+\ii t)^7$ shows that $u,v,A$ are the three positive roots of $t^6-21t^4+35t^2-7$. Sign changes isolate them in $(0,1),(1,2),(4,5)$, respectively. Bisect each interval 48 times, retaining the sign change. For each triple, omit its three zero evaluations and evaluate the others in factored form. Discard mixed signs. For negative signs negate both numerator and denominator. Bound each sum by endpoint sums, each product by the extrema of the four endpoint products, and reciprocals by reversing the positive endpoints. Taking the smallest lower and upper bounds over the retained triples gives the displayed enclosures after rounding outwards. The supplement's \textit{CubicCertificate.py} performs these steps with rational endpoints. The upper bound for deletion $4$ is strictly below every other lower bound.
\end{proof}

\begin{prop}\label{seven}
In degree seven with $r=1$ and $N=12$, the unique minimizing deletion is $\{9\}$.
\end{prop}
\begin{proof}
Here $k=4$ and $s=1$. For $J_i=\{1,\ldots,11\}\setminus\{i\}$, with $i=0$ denoting no deletion, put $b_i=10^{16}\tau(J_i)$. The following strict bounds separate the two smallest values:
\[
 \begin{aligned}
 476\,664\,524 &< b_9 < 476\,664\,525,\\
 476\,666\,382 &< b_1 < 476\,666\,383,\\
 \min_{i\ne1,9} b_i &> 953\,088\,020.
 \end{aligned}
\]
We give the details of the finite calculation. The six positive sites are the positive roots of
\[
 \Re((1+\ii t)^{12})=\sum_{j=0}^6(-1)^j\binom{12}{2j}t^{2j}.
\]
Indeed their angles are $(2j+1)\pi/24$ for $0\le j<6$. Consecutive entries of $0,1/4,1/2,1,2,3,8$ bracket sign changes and account for all six roots by evenness. Reflect these roots to obtain the full grid, then drop $x_0=-A$, where $A=x_{11}$. By integration of even sine and cosine powers in Section~\ref{sec:grid},
\[
 L(x^{2j})=\binom4j/\binom8{2j}\quad(0\le j\le4).
\]
Odd moments of $L$ vanish. Thus $L_*(x^{2j})=L(x^{2j})$ and $L_*(x^{2j+1})=L(x^{2j+2})/A$ for $0\le j\le3$.

The space $\PP_7$ has dimension eight. Since at least ten sites survive, a nonzero feasible polynomial cannot vanish on all of them, so its evaluation sum is positive. Normalizing this sum to one leaves an affine space of dimension seven. As in Proposition~\ref{cubic}, at a vertex at least seven evaluations vanish, and the degree bound forces exactly seven distinct roots.

Thus we enumerate all seven-element subsets $R$ of $J_i$. Keep a subset exactly when $\#\{h\in R:h>j\}$ has constant parity over $j\in J_i\setminus R$, which is the common-sign test for $\prod_{h\in R}(x-x_h)$. This leaves 70 candidates for $i=0$ and 40 for each other $i$. Bisect the six brackets 96 times. Evaluate the numerator by expanding the product in increasing root order and applying the moments above. Evaluate the denominator in factored form, omitting zero terms. The rational interval operations of Proposition~\ref{cubic} give the stated bounds. The supplement's \textit{SeventhCertificate.py} verifies them and records all twelve enclosures.
\end{proof}

\paragraph{Open problems.}
For $k\ge2$, suppose $\pi$ assigns zero mass to each Gaussian node and $D_{2k-1}(\mu;\pi)=1/q$. Must $\pi$ be a mixture as in Proposition~\ref{oddmix}? The gap tests of Section~2 force each Gaussian gap to have mass $1/q$ under these hypotheses. The question is whether the conditional laws in the gaps can be coupled to form positive quadrature rules.

For which admissible $(k,r,N)$ in odd degree does deleting indices $1,\ldots,r$ minimize the optimized weight? For fixed $k\ge2$, does this hold for all sufficiently large $N$ uniformly in $r$?

Can every fixed interior target on a bounded interval be realized at the minimum count with a polynomial lower bound for the reoptimized weights? The existence construction may place many nodes close to the original quadrature nodes. A second question is the best possible worst-case weight when the sites themselves may be chosen. The trivial bound $1/n$ from the empty deletion pattern leaves a gap. Controlling both spacing and the smallest surviving weight would connect exact robustness to numerical conditioning.

\appendix
\section{Residue proof of the mode identities}
We record a separate derivation of \eqref{modes} with the same sites. At a root of $g$, writing $H=\ii v$ gives $g'=-v\theta'$. Thus $H/g$ and $H^*/g$ have residues $-\ii/\theta'$ and $\ii/\theta'$. Consider
\[
 \frac{p}{DD^*}\left(\frac Hg-\frac{D}{\ii A}\right).
\]
The factor $D$ cancels termwise. The parenthesis also equals $-H^*/g-D^*/(\ii A)$, giving cancellation at zeros of $D^*$ with multiplicities. Indeed $D,D^*$ have no common zero since $D-D^*=2\ii A$ and $D(a_i)\ne0$, and $g$ has only real zeros. The two summands contribute $-\ii\beta_j p(x_j)$ at roots of $g$ and $\ii w_i p(a_i)$ at roots of $A$, respectively. At $a$ the two simple-pole contributions add. No other $a_i$ is a root of $g$ since $\theta(a_i)-\ell i\pi\in(0,\pi/2)$ for $i>0$. The function is $O(x^{-2})$ at infinity, proving the constant mode.
For $1\le d\le r$ use
\[
 \frac{pD^{d-1}H^*}{(D^*)^{d+1}g}
 =\frac{pD^{d-1}E^*(D^*)^{\ell-d-1}}g.
\]
The numerator has degree at most $2k+1+q(\ell-2)=N-2$. The residues are $\ii\beta_j p(x_j)Y_j^d$. Their sum vanishes, and conjugation gives the negative modes.

\section{Numerical illustration}
For the uniform probability measure on $[-1,1]$ we checked the disjoint rules of Proposition~\ref{weak} in both parities for $1\le k\le4$ and $1\le r\le3$, including the odd gap counts. For each of the 5,026 deletion patterns across these 24 designs we also minimized the largest absolute moment residual over nonnegative weights summing to one, without using the block decomposition. After clipping tiny negative entries to zero and renormalizing, the largest observed residual was below $1.76\cdot10^{-10}$. We also solved the even grid programs for $1\le k\le4$, $r\in\{1,2\}$ and $0\le s\le k$, including repeated phases when $q$ divides $N$. Every deletion pattern of size at most $r$ gave a positive optimized minimum.

The supplement includes \textit{ReweightCheck.py}, its dependencies and a run log. In degree four with $r=3$, $N=13$, enumeration of all $378$ patterns of zero through three deletions gave minima $1.3732\cdot10^{-7}$ for the product and $2.7344\cdot10^{-5}$ after optimization. For $r=1$ the following values use the affine formula above and linear programming in degree three. The last column divides by the rate in Theorem~\ref{rates}.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Degree & $N$ & $\rho^*_m$ & Ratio\\
\midrule
1 & 101 & $9.4741\cdot10^{-3}$ & 1.0874\\
1 & 100001 & $9.9994\cdot10^{-6}$ & 1.0002\\
3 & 20 & $3.1700\cdot10^{-4}$ & 0.3623\\
3 & 160 & $4.9226\cdot10^{-6}$ & 0.2619\\
\bottomrule
\end{tabular}
\end{center}
These floating-point checks are illustrative. The proofs of Propositions~\ref{cubic} and~\ref{seven} instead use exact rational interval arithmetic.

\paragraph{AI assistance and verification.}
OpenAI ChatGPT (GPT-6.3 Astra) assisted extensively with developing the proofs, drafting the manuscript and writing the verification code. Review reports from Anthropic Claude Opus 5.6, Google Gemini 3.1 Pro and Gemini 4 Neon informed the revisions. Claude Opus 5.6 suggested the odd-degree correction in Theorem~\ref{rates}, the lower bounds and even classification in Proposition~\ref{weak}, the finite-grid argument in Lemma~\ref{margin}, and the atomless depth comparison. It also proposed the mixture characterization in Proposition~\ref{mix} and the odd-degree argument in Proposition~\ref{oddmix}, and identified both counterexamples in Section~7. Python was used for the exact rational interval calculations in the proofs of Propositions~\ref{cubic} and~\ref{seven}. The numerical illustrations used NumPy and SciPy. No formal verification is claimed.
\end{document}